\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.8in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{float}
\usepackage{newunicodechar}
\usepackage{xurl}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\usepackage{fancyhdr}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[R]{\thepage}}
\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}
\newunicodechar{₀}{\ensuremath{_{0}}}
\newunicodechar{₁}{\ensuremath{_{1}}}
\newunicodechar{₂}{\ensuremath{_{2}}}
\newunicodechar{₃}{\ensuremath{_{3}}}
\newunicodechar{₄}{\ensuremath{_{4}}}
\newunicodechar{₅}{\ensuremath{_{5}}}
\newunicodechar{₆}{\ensuremath{_{6}}}
\newunicodechar{₇}{\ensuremath{_{7}}}
\newunicodechar{₈}{\ensuremath{_{8}}}
\newunicodechar{₉}{\ensuremath{_{9}}}
\DeclareUnicodeCharacter{00B2}{\ensuremath{^{2}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\hypersetup{pdftitle={Translation of Mizar CCL and its support to Lean 4},pdfauthor={Lars Warren Ericson}}
\newcounter{savedtable}
\begin{document}

\begin{titlepage}
\thispagestyle{empty}
\centering
\vspace*{3.2cm}
{\Huge\bfseries Translation of Mizar CCL\\ and its support to Lean 4\par}
\vspace{2cm}
{\Large Lars Warren Ericson\par}
\vspace{0.4cm}
{\large Catskills Research Company\par}
\vspace{0.3cm}
{\large \href{https://github.com/catskillsresearch/MizarCCL}{github.com/catskillsresearch/MizarCCL}\par}
\vspace{0.2cm}
{\large lars.ericson@catskillsresearch.com\par}
\vspace{1.5cm}
{\large December 27, 2026\par}
\vspace{1cm}
{\large\textbf{Palomar Registration: PALOMAR-2027-01-03-000097 v1}\par}
\vfill
{\small\textcopyright\ 2026 Lars Warren Ericson\par}
\end{titlepage}

\begin{abstract}
This report documents a pure formalization: a translation into standalone Lean~4 (v4.37.1) \cite{Lean4} of the articles of the Mizar Mathematical Library \cite{MML,Grabowski2010} that formalize and support \emph{A Compendium of Continuous Lattices} by Gierz, Hofmann, Keimel, Lawson, Mislove, and Scott \cite{Gierz1980}. The translation contains no original mathematical work. It comprises 368 Mizar articles and the built-in article \texttt{HIDDEN}, giving 369 Lean files with 540,749 lines, together with six capstone files containing 11,728 lines. The development is built on the defined type \texttt{TarskiSet} and does not use Mathlib. It separates into a foundations and support layer (310 articles and \texttt{HIDDEN}) and a Compendium core (58 articles). Every article of the closure is translated and every Mizar-labelled item has a proved Lean counterpart, with the adaptations noted below. This coverage is distinct from fidelity to the Mizar statements: the Lean adaptation of the foundational universe axiom \texttt{TARSKI:3} is stated across Lean universes and omits the power-set witness and inaccessibility clauses of the Mizar axiom, and the derived universe theorem \texttt{ZFMISC\_1:112} is adapted in the same way.

The translated articles contain 27,050 public theorems. Their effective dependency graph has 659,130 edges, and 10,494 frontier theorems together cover every public theorem. A three-level capstone pyramid combines these into 368 article capstones, 176 family capstones, and 15 domain capstones. The translated library and its capstones are fully checked by Lean and contain no \texttt{sorry}, \texttt{admit}, or custom \texttt{axiom}; their proofs use only Lean's standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No counterexamples were found.

All 368 translations were generated by AI agents, Cursor Grok 4.6 for \texttt{TARSKI} and Grok Bot for the remaining 367 articles; no article was translated by hand, and correctness rests on the Lean kernel.

None of the original Mizar authors or the authors of the Compendium was contacted.

\end{abstract}

\clearpage
\tableofcontents
\clearpage
\listoffigures
\clearpage

\section{Introduction}
The Mizar Mathematical Library (MML) contains a series of articles, principally the \texttt{WAYBEL} and \texttt{YELLOW} families, devoted to continuous lattices and related domain theory as presented in the Compendium \cite{Gierz1980}. This project translates those articles and every MML article on which they depend into Lean~4. The source is Mizar 7.13.01 / MML 4.181.1147, at revision \texttt{047822c4d814630b28eec8ca6b455e9eb912d5ff}, vendored in \href{https://github.com/catskillsresearch/MizarCCL/tree/main/vendor/mml}{\texttt{vendor/mml}}. The original Mizar articles are offered by the Association of Mizar Users under GPL-3.0-or-later or CC-BY-SA-3.0. The repository snapshot, including the Lean translation and the vendored Mizar articles, is released under the GNU General Public License, version 3 (GPL-3.0), which is one of those licences.

Each Mizar article corresponds to one Lean module with the same name, and the translation follows the dependency order recorded in \href{https://github.com/catskillsresearch/MizarCCL/blob/main/mizarccl_translation_order.yaml}{\texttt{mizarccl\_translation\_order.yaml}}. The 58 core articles are the seeds of this dependency closure. The remaining 310 articles are the supporting closure. \texttt{HIDDEN}, which describes Mizar's built-in concepts, is translated as an additional foundational module.

All mathematical content belongs to the original Mizar authors and to the mathematical literature on which their articles draw. The work reported here consists solely of translating that content and organizing the resulting library. The catalog tables below give, for every article, its original title, authors, year, bibliographic citation, and a pair of links to the Mizar source and the Lean translation in the repository. No source text is reproduced in this report.

\subsection{How the translation was produced}
No article was translated by hand. All 369 Lean files were generated by AI agents and are accepted only because they compile under the Lean kernel. Cursor Grok~4.6, working in the Cursor IDE, translated \texttt{TARSKI} and built the initial Palomar Comparator kit and the initial \texttt{TARSKI} write-up. From 24 December 2026, Grok Bot, an AI agent by Cursor that chooses its underlying models automatically, translated the remaining 367 articles in the order of \texttt{mizarccl\_translation\_order.yaml}. It also converted the files to module format, upgraded the toolchain to Lean v4.37.1, built the theorem dependency graph, the curated Challenge and the capstone audit, wrote this report, and made the revisions requested in Palomar review.

The author chose the formalization route, directed the work article by article, set the standards (no \texttt{sorry} or \texttt{axiom}, zero linter warnings, Mizar axioms as explicit hypotheses), and reviewed the results.

\subsection{Set-theoretic foundation and translation choices}
Mizar treats sets as a single untyped sort. In Lean, \texttt{HIDDEN} (\href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/hidden.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HIDDEN.lean}{Lean}) defines \texttt{TarskiSet} as the quotient of Aczel pre-sets by extensional equivalence \cite{Aczel1988}, and defines membership on that quotient. \texttt{TARSKI} (\href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tarski.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{Lean}) develops Tarski--Grothendieck set theory \cite{Tarski1938,Tarski1939}.

The translation uses the Lean module system throughout. Mizar's universe axiom \texttt{TARSKI:3} is represented through Lean universe polymorphism: the collection of all sets in one universe is a set in the next universe, and the lift between universes preserves and reflects equality and membership. This representation proves the containment and subset-closure clauses. Where the original development uses the power-set or inaccessibility clauses of the universe axiom, the Lean development uses alternative arguments from previously translated results, or carries the required conditions as explicit theorem assumptions. For example, the Zermelo well-ordering theorem in \texttt{WELLORD2} (\href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/wellord2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WELLORD2.lean}{Lean}) is proved using a Hartogs bound and transfinite enumeration with choice. These adaptations preserve the translated statements of the later theorems while keeping the library free of custom axioms. The adapted \texttt{TARSKI:3} statement itself, the similarly adapted \texttt{ZFMISC\_1:112}, and the laws showing that the universe lift reflects equality and preserves and reflects membership are library-level results; the Comparator configuration of the Palomar Challenge does not select them.

The root module \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL.lean}{\texttt{MizarCCL.lean}} imports the complete library. The library has no external Lean package dependencies.

\subsection{Extraction of metadata and references}
The script \href{https://github.com/catskillsresearch/MizarCCL/blob/main/scripts/analyze_mizarccl.py}{\texttt{scripts/analyze\_mizarccl.py}} reads the header of every Mizar article to obtain its title, authors, and date received. The 369 source files were received between 1989 and 2012. The same script scans Mizar comments and Lean documentation for literature references and writes a deduplicated bibliography. Each original Mizar article is included as a bibliographic entry, preserving attribution to its authors.

Explicit external literature citations occur in the comments of \texttt{TARSKI} \cite{Tarski1938,Tarski1939} and in the bibliography at the end of \texttt{WEIERSTR} \cite{Dieudonne1960,Kelley1955,Yosida1968}. Comments in the Compendium core also refer to the Compendium by name or by page, theorem, and section; 268 page-specific comments occur in 22 core articles. The Lean documentation additionally names the Aczel construction used for sets. Editorial revision notes and dates recording the movement of material between Mizar articles are not treated as literature references.

Line counts are physical lines, including comments and blank lines. Theorem counts and dependency statistics come from the compiled library at revision \texttt{8806f38}; the subsequent capstone addition left the translated article files unchanged.

\section{Overview of the two layers}
\begin{table}[H]
\centering
\small
\begin{tabular}{lrrrrr}
\toprule
Layer & Lean files & Mizar lines & Lean lines & Public theorems & Frontier \\
\midrule
Foundations and support & 311 & 595,009 & 443,393 & 23,363 & 9,200 \\
Compendium core & 58 & 130,785 & 97,356 & 3,687 & 1,294 \\
\midrule
Total translation & 369 & 725,794 & 540,749 & 27,050 & 10,494 \\
Capstone pyramid & 6 & -- & 11,728 & -- & -- \\
\bottomrule
\end{tabular}
\caption{Size of the foundations and support layer, the Compendium core, and the capstone pyramid.}
\label{tab:overview}
\end{table}

The foundations layer contains 86.4\% of the public theorems, and the Compendium core contains the remaining 13.6\%. Across the translated files there are 7,082 direct Lean imports: 5,961 within the foundations, 373 within the Compendium core, 736 from the core into the foundations, and 12 from supporting articles into earlier core articles. The last group arises because the library developed chronologically, and some later general-purpose articles build on earlier continuous-lattice articles. The classification follows the seed list in the translation order, so these supporting articles remain in the foundations layer.

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth,height=0.80\textheight,keepaspectratio]{foundations_vs_ccl_blueprint.png}
\caption{Domain-level Lean import graph separating the foundations and support layer from the Compendium core. Cross-layer arrows show each core-to-foundation connection with at least ten imports, the strongest such connection for every core theme, and all reverse connections.}
\label{fig:blueprint}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth,height=0.78\textheight,keepaspectratio]{domain_import_matrix.png}
\caption{Complete matrix of Lean imports between distinct domains, aggregated from the import statements of the translated files.}
\label{fig:matrix}
\end{figure}

\subsection{Summary by domain}
The foundations are organized by the mathematical domains used in the capstone pyramid. Five supporting articles on domain theory and coherent spaces share a capstone domain with the \texttt{YELLOW} family; here they are listed separately within the foundations. \texttt{TOPMETR2} is listed with metric spaces and the topology of real spaces. The Compendium core is organized by mathematical theme.

{\small
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.43\linewidth}rrrr}
\toprule
Domain & Files & Lean lines & Theorems & Frontier \\
\midrule
\endfirsthead
\toprule
Domain & Files & Lean lines & Theorems & Frontier \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{5}{l}{\textbf{Foundations and support}} \\
Sets and finite sets & 14 & 11,989 & 1,529 & 757 \\
Relations and functions & 29 & 39,441 & 2,543 & 1,157 \\
Finite sequences and finite operations & 12 & 21,882 & 1,169 & 460 \\
Ordinals, cardinals, and well-orderings & 16 & 27,320 & 1,222 & 370 \\
Formal logic, set-theoretic models, and discrete structures & 33 & 55,103 & 2,248 & 836 \\
Number systems and arithmetic & 32 & 43,850 & 3,191 & 1,282 \\
Sequences, real functions, measure, and probability & 24 & 38,967 & 2,006 & 839 \\
Groups, monoids, and universal algebra & 48 & 58,953 & 3,049 & 1,147 \\
Linear spaces and geometry & 28 & 37,746 & 1,744 & 677 \\
Orders, lattices, and filters & 15 & 20,689 & 931 & 322 \\
Supporting domain theory and coherent spaces & 5 & 8,852 & 504 & 157 \\
General topology & 23 & 29,301 & 1,319 & 522 \\
Metric spaces and topology of real spaces & 15 & 23,055 & 643 & 232 \\
Categories, functors, and natural transformations & 17 & 26,245 & 1,265 & 442 \\
\midrule
\multicolumn{5}{l}{\textbf{Compendium core}} \\
Ordered structures and the way-below relation & 11 & 15,598 & 863 & 350 \\
Continuous, algebraic, and meet-continuous lattices & 16 & 27,916 & 874 & 298 \\
Scott and Lawson topologies & 13 & 20,420 & 707 & 264 \\
Injective spaces and retracts & 4 & 8,947 & 263 & 71 \\
Scott-continuous maps and function spaces & 3 & 5,964 & 193 & 62 \\
Galois connections, categories, and duality & 7 & 14,412 & 634 & 192 \\
Weights and compactness & 4 & 4,099 & 153 & 57 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\section{Foundations and support}
This layer consists of the 310 supporting Mizar articles and \texttt{HIDDEN}. Within each domain, articles are listed in translation order. The numerical columns give Lean lines, public theorems, and effective frontier theorems.

\subsection{Sets and finite sets}
\label{sec:found_Sets}
Built-in concepts, Tarski--Grothendieck set theory, Boolean operations, pairs, subsets, and families of sets. This group contains 14 Lean files, 11,989 lines, and 1,529 public theorems, of which 757 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{HIDDEN} & Built-in Concepts \cite{mml_HIDDEN}. \newline {\footnotesize Andrzej Trybulec, 1989} {\footnotesize Literature: \cite{Aczel1988}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/hidden.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HIDDEN.lean}{Lean} & 207 & 21 & 3 \\[3pt]
\texttt{TARSKI} & Tarski Grothendieck Set Theory \cite{mml_TARSKI}. \newline {\footnotesize Andrzej Trybulec, 1989} {\footnotesize Literature: \cite{Tarski1938,Tarski1939,Aczel1988}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tarski.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{Lean} & 652 & 40 & 5 \\[3pt]
\texttt{XBOOLE\_0} & Boolean Properties of Sets - Definitions \cite{mml_XBOOLE_0}. \newline {\footnotesize Library Committee, 2002} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/xboole_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_0.lean}{Lean} & 399 & 51 & 10 \\[3pt]
\texttt{XBOOLE\_1} & Boolean Properties of Sets - Theorems \cite{mml_XBOOLE_1}. \newline {\footnotesize Library Committee, 2002} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/xboole_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_1.lean}{Lean} & 1,179 & 122 & 43 \\[3pt]
\texttt{ENUMSET1} & Enumerated Sets \cite{mml_ENUMSET1}. \newline {\footnotesize Andrzej Trybulec, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/enumset1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ENUMSET1.lean}{Lean} & 681 & 112 & 53 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Relations and functions}
\label{sec:found_RelationsAndFunctions}
Binary and many-argument relations, total and partial functions, equivalence relations, Cartesian products, recursive definitions, and the preliminaries of mathematical structures. This group contains 29 Lean files, 39,441 lines, and 2,543 public theorems, of which 1,157 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{RELAT\_1} & Relations and Their Basic Properties \cite{mml_RELAT_1}. \newline {\footnotesize Edmund Woronowicz, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/relat_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RELAT_1.lean}{Lean} & 2,029 & 216 & 57 \\[3pt]
\texttt{FUNCT\_1} & Functions and Their Basic Properties \cite{mml_FUNCT_1}. \newline {\footnotesize Czesław Byliński, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/funct_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FUNCT_1.lean}{Lean} & 1,826 & 150 & 40 \\[3pt]
\texttt{GRFUNC\_1} & Graphs of Functions \cite{mml_GRFUNC_1}. \newline {\footnotesize Czesław Byliński, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/grfunc_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/GRFUNC_1.lean}{Lean} & 519 & 40 & 14 \\[3pt]
\texttt{RELAT\_2} & Properties of Binary Relations \cite{mml_RELAT_2}. \newline {\footnotesize Edmund Woronowicz, Anna Zalewska, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/relat_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RELAT_2.lean}{Lean} & 618 & 66 & 48 \\[3pt]
\texttt{RELSET\_1} & Relations Defined on Sets \cite{mml_RELSET_1}. \newline {\footnotesize Edmund Woronowicz, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/relset_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RELSET_1.lean}{Lean} & 484 & 43 & 26 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Finite sequences and finite operations}
\label{sec:found_FiniteSequences}
Finite sets, finite sequences, and operations extended to finite collections. This group contains 12 Lean files, 21,882 lines, and 1,169 public theorems, of which 460 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{FINSET\_1} & Finite Sets \cite{mml_FINSET_1}. \newline {\footnotesize Agata Darmochwał, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/finset_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FINSET_1.lean}{Lean} & 1,046 & 80 & 38 \\[3pt]
\texttt{FINSUB\_1} & Boolean Domains \cite{mml_FINSUB_1}. \newline {\footnotesize Andrzej Trybulec, Agata Darmochwał, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/finsub_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FINSUB_1.lean}{Lean} & 348 & 35 & 21 \\[3pt]
\texttt{SETWISEO} & Semilattice Operations on Finite Subsets \cite{mml_SETWISEO}. \newline {\footnotesize Andrzej Trybulec, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/setwiseo.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SETWISEO.lean}{Lean} & 2,377 & 90 & 36 \\[3pt]
\texttt{FINSEQ\_1} & Segments of Natural Numbers and Finite Sequences \cite{mml_FINSEQ_1}. \newline {\footnotesize Grzegorz Bancerek, Krzysztof Hryniewiecki, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/finseq_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FINSEQ_1.lean}{Lean} & 2,040 & 146 & 34 \\[3pt]
\texttt{FINSEQ\_2} & Finite Sequences and Tuples of Elements of a Non-empty Sets \cite{mml_FINSEQ_2}. \newline {\footnotesize Czesław Byliński, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/finseq_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FINSEQ_2.lean}{Lean} & 1,826 & 159 & 58 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Ordinals, cardinals, and well-orderings}
\label{sec:found_OrdinalsAndCardinals}
Ordinal and cardinal arithmetic, well-orderings, the axiom of choice, and Tarski's classes and ranks. This group contains 16 Lean files, 27,320 lines, and 1,222 public theorems, of which 370 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{ORDINAL1} & The Ordinal Numbers. Transfinite Induction and Defining by Transfinite Induction \cite{mml_ORDINAL1}. \newline {\footnotesize Grzegorz Bancerek, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/ordinal1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ORDINAL1.lean}{Lean} & 1,168 & 68 & 16 \\[3pt]
\texttt{WELLORD1} & The Well Ordering Relations \cite{mml_WELLORD1}. \newline {\footnotesize Grzegorz Bancerek, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/wellord1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WELLORD1.lean}{Lean} & 1,896 & 67 & 13 \\[3pt]
\texttt{WELLORD2} & Zermelo Theorem and Axiom of Choice. The correspondence of well ordering relations and ordinal numbers \cite{mml_WELLORD2}. \newline {\footnotesize Grzegorz Bancerek, 1989} {\footnotesize Literature: \cite{Aczel1988}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/wellord2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WELLORD2.lean}{Lean} & 1,707 & 36 & 7 \\[3pt]
\texttt{ORDINAL2} & Sequences of Ordinal Numbers. Beginnings of Ordinal Arithmetics \cite{mml_ORDINAL2}. \newline {\footnotesize Grzegorz Bancerek, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/ordinal2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ORDINAL2.lean}{Lean} & 2,497 & 117 & 35 \\[3pt]
\texttt{ORDINAL3} & Ordinal Arithmetics \cite{mml_ORDINAL3}. \newline {\footnotesize Grzegorz Bancerek, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/ordinal3.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ORDINAL3.lean}{Lean} & 1,796 & 95 & 28 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Formal logic, set-theoretic models, and discrete structures}
\label{sec:found_LogicAndDiscreteStructures}
Formal languages and models of set theory and logic, together with trees, graphs, circuits, and other discrete structures used elsewhere in the dependency closure. This group contains 33 Lean files, 55,103 lines, and 2,248 public theorems, of which 836 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{TREES\_1} & Introduction to Trees \cite{mml_TREES_1}. \newline {\footnotesize Grzegorz Bancerek, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/trees_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TREES_1.lean}{Lean} & 1,458 & 69 & 23 \\[3pt]
\texttt{TREES\_2} & König's Lemma \cite{mml_TREES_2}. \newline {\footnotesize Grzegorz Bancerek, 1991} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/trees_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TREES_2.lean}{Lean} & 2,254 & 61 & 33 \\[3pt]
\texttt{REWRITE1} & Reduction Relations \cite{mml_REWRITE1}. \newline {\footnotesize Grzegorz Bancerek, 1995} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/rewrite1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/REWRITE1.lean}{Lean} & 1,905 & 92 & 35 \\[3pt]
\texttt{TREES\_A} & Replacement of Subtrees in a Tree \cite{mml_TREES_A}. \newline {\footnotesize Oleg Okhotnikov, 1995} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/trees_a.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TREES_A.lean}{Lean} & 605 & 25 & 8 \\[3pt]
\texttt{PRE\_FF} & Two Programs for SCM. Part I - Preliminaries \cite{mml_PRE_FF}. \newline {\footnotesize Grzegorz Bancerek, Piotr Rudnicki, 1993} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/pre_ff.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/PRE_FF.lean}{Lean} & 1,012 & 32 & 15 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Number systems and arithmetic}
\label{sec:found_Numbers}
Natural numbers, integers, rational, real, extended real, and complex numbers, with their arithmetic and ordering. This group contains 32 Lean files, 43,850 lines, and 3,191 public theorems, of which 1,282 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{ARYTM\_3} & Arithmetic of Non Negative Rational Numbers \cite{mml_ARYTM_3}. \newline {\footnotesize Grzegorz Bancerek, 1998} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/arytm_3.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ARYTM_3.lean}{Lean} & 2,473 & 142 & 22 \\[3pt]
\texttt{ARYTM\_2} & Non negative real numbers. Part I \cite{mml_ARYTM_2}. \newline {\footnotesize Andrzej Trybulec, 1998} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/arytm_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ARYTM_2.lean}{Lean} & 1,878 & 100 & 15 \\[3pt]
\texttt{ARYTM\_1} & Non negative real numbers. Part II \cite{mml_ARYTM_1}. \newline {\footnotesize Andrzej Trybulec, 1998} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/arytm_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ARYTM_1.lean}{Lean} & 508 & 46 & 15 \\[3pt]
\texttt{NUMBERS} & Subsets of Complex Numbers \cite{mml_NUMBERS}. \newline {\footnotesize Andrzej Trybulec, 2003} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/numbers.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/NUMBERS.lean}{Lean} & 849 & 64 & 25 \\[3pt]
\texttt{ARYTM\_0} & Introduction to Arithmetics \cite{mml_ARYTM_0}. \newline {\footnotesize Andrzej Trybulec, 2003} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/arytm_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ARYTM_0.lean}{Lean} & 1,149 & 58 & 6 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Sequences, real functions, measure, and probability}
\label{sec:found_Analysis}
Sequences, series, real and complex functions, suprema and infima, measure, and probability. This group contains 24 Lean files, 38,967 lines, and 2,006 public theorems, of which 839 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{VALUED\_0} & Number-Valued Functions \cite{mml_VALUED_0}. \newline {\footnotesize Library Committee, 2007} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/valued_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/VALUED_0.lean}{Lean} & 816 & 108 & 70 \\[3pt]
\texttt{SUPINF\_1} & Infimum and Supremum of the Set of Real Numbers. Measure Theory \cite{mml_SUPINF_1}. \newline {\footnotesize Józef Białas, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/supinf_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SUPINF_1.lean}{Lean} & 276 & 24 & 12 \\[3pt]
\texttt{VALUED\_1} & Properties of Number-Valued Functions \cite{mml_VALUED_1}. \newline {\footnotesize Library Committee, 2007} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/valued_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/VALUED_1.lean}{Lean} & 1,297 & 121 & 45 \\[3pt]
\texttt{SEQ\_1} & Real Sequences and Basic Operations on Them \cite{mml_SEQ_1}. \newline {\footnotesize Jarosław Kotowicz, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/seq_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SEQ_1.lean}{Lean} & 861 & 77 & 31 \\[3pt]
\texttt{COMSEQ\_1} & Complex Sequences \cite{mml_COMSEQ_1}. \newline {\footnotesize Agnieszka Banachowicz, Anna Winnicka, 1993} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/comseq_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/COMSEQ_1.lean}{Lean} & 705 & 65 & 23 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Groups, monoids, and universal algebra}
\label{sec:found_Algebra}
Groups, monoids, universal and many-sorted algebras, closure operators, and matrices. This group contains 48 Lean files, 58,953 lines, and 3,049 public theorems, of which 1,147 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{PBOOLE} & Manysorted Sets \cite{mml_PBOOLE}. \newline {\footnotesize Andrzej Trybulec, 1993} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/pboole.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/PBOOLE.lean}{Lean} & 1,439 & 196 & 111 \\[3pt]
\texttt{MBOOLEAN} & Definitions and Basic Properties of Boolean \& Union of Many Sorted Sets \cite{mml_MBOOLEAN}. \newline {\footnotesize Artur Korniłowicz, 1995} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/mboolean.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/MBOOLEAN.lean}{Lean} & 624 & 44 & 35 \\[3pt]
\texttt{PZFMISC1} & Some Basic Properties of Many Sorted Sets \cite{mml_PZFMISC1}. \newline {\footnotesize Artur Korniłowicz, 1995} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/pzfmisc1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/PZFMISC1.lean}{Lean} & 940 & 92 & 78 \\[3pt]
\texttt{MSSUBFAM} & Certain Facts about Families of Subsets of Many Sorted Sets \cite{mml_MSSUBFAM}. \newline {\footnotesize Artur Korniłowicz, 1995} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/mssubfam.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/MSSUBFAM.lean}{Lean} & 1,150 & 83 & 41 \\[3pt]
\texttt{ALGSTR\_0} & Basic Algebraic Structures \cite{mml_ALGSTR_0}. \newline {\footnotesize Library Committee, 2007} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/algstr_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ALGSTR_0.lean}{Lean} & 525 & 40 & 15 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Linear spaces and geometry}
\label{sec:found_LinearSpaces}
Vector spaces, normed, Banach, and Hilbert spaces, convexity, and Euclidean geometry. This group contains 28 Lean files, 37,746 lines, and 1,744 public theorems, of which 677 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{RLVECT\_1} & Vectors in Real Linear Space \cite{mml_RLVECT_1}. \newline {\footnotesize Wojciech A. Trybulec, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/rlvect_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RLVECT_1.lean}{Lean} & 2,134 & 89 & 34 \\[3pt]
\texttt{RLSUB\_1} & Subspaces and Cosets of Subspaces in Real Linear Space \cite{mml_RLSUB_1}. \newline {\footnotesize Wojciech A. Trybulec, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/rlsub_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RLSUB_1.lean}{Lean} & 1,065 & 90 & 26 \\[3pt]
\texttt{VECTSP\_1} & Abelian Groups, Fields and Vector Spaces \cite{mml_VECTSP_1}. \newline {\footnotesize Eugeniusz Kusak, Wojciech Leończuk, Michał Muzalewski, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/vectsp_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/VECTSP_1.lean}{Lean} & 1,253 & 64 & 29 \\[3pt]
\texttt{RLSUB\_2} & Operations on Subspaces in Real Linear Space \cite{mml_RLSUB_2}. \newline {\footnotesize Wojciech A. Trybulec, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/rlsub_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RLSUB_2.lean}{Lean} & 1,477 & 87 & 11 \\[3pt]
\texttt{VECTSP\_2} & Construction of Rings and Left-, Right-, and Bi-Modules over a Ring \cite{mml_VECTSP_2}. \newline {\footnotesize Michał Muzalewski, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/vectsp_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/VECTSP_2.lean}{Lean} & 1,007 & 42 & 21 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Orders, lattices, and filters}
\label{sec:found_Orders}
Orders, lattices, filters, and related algebraic structures that precede the theory of continuous lattices. This group contains 15 Lean files, 20,689 lines, and 931 public theorems, of which 322 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{ORDERS\_1} & Partially Ordered Sets \cite{mml_ORDERS_1}. \newline {\footnotesize Wojciech A. Trybulec, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/orders_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ORDERS_1.lean}{Lean} & 2,188 & 113 & 68 \\[3pt]
\texttt{ABIAN} & Abian's Fixed Point Theorem \cite{mml_ABIAN}. \newline {\footnotesize Piotr Rudnicki, Andrzej Trybulec, 1997} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/abian.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ABIAN.lean}{Lean} & 1,174 & 47 & 24 \\[3pt]
\texttt{ORDERS\_2} & Kuratowski - Zorn Lemma \cite{mml_ORDERS_2}. \newline {\footnotesize Wojciech A. Trybulec, Grzegorz Bancerek, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/orders_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ORDERS_2.lean}{Lean} & 1,011 & 61 & 28 \\[3pt]
\texttt{LATTICES} & Introduction to Lattice Theory \cite{mml_LATTICES}. \newline {\footnotesize Stanisław Żukowski, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/lattices.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/LATTICES.lean}{Lean} & 926 & 45 & 10 \\[3pt]
\texttt{FILTER\_0} & Filters - Part I. Implicative Lattices \cite{mml_FILTER_0}. \newline {\footnotesize Grzegorz Bancerek, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/filter_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FILTER_0.lean}{Lean} & 1,678 & 93 & 20 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Supporting domain theory and coherent spaces}
\label{sec:found_ContinuousLattices}
Supporting articles on domains of topological spaces and coherent spaces, classified outside the 58 core articles. This group contains 5 Lean files, 8,852 lines, and 504 public theorems, of which 157 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{TDLAT\_1} & The Lattice of Domains\_of of a Topological Space \cite{mml_TDLAT_1}. \newline {\footnotesize Toshihiko Watanabe, 1992} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tdlat_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TDLAT_1.lean}{Lean} & 1,533 & 62 & 4 \\[3pt]
\texttt{TDLAT\_2} & Completeness of the Lattices of Domains of a Topological Space \cite{mml_TDLAT_2}. \newline {\footnotesize Zbigniew Karno, Toshihiko Watanabe, 1992} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tdlat_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TDLAT_2.lean}{Lean} & 1,637 & 112 & 48 \\[3pt]
\texttt{TDLAT\_3} & The Lattice of Domains of an Extremally Disconnected Space \cite{mml_TDLAT_3}. \newline {\footnotesize Zbigniew Karno, 1992} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tdlat_3.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TDLAT_3.lean}{Lean} & 1,227 & 64 & 29 \\[3pt]
\texttt{COH\_SP} & Coherent Space \cite{mml_COH_SP}. \newline {\footnotesize Jarosław Kotowicz, Konrad Raczkowski, 1992} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/coh_sp.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/COH_SP.lean}{Lean} & 1,512 & 120 & 25 \\[3pt]
\texttt{COHSP\_1} & Continuous, Stable, and Linear Maps of Coherence Spaces \cite{mml_COHSP_1}. \newline {\footnotesize Grzegorz Bancerek, 1995} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/cohsp_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/COHSP_1.lean}{Lean} & 2,943 & 146 & 51 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{General topology}
\label{sec:found_GeneralTopology}
Topological spaces, continuous maps, separation axioms, compactness, connectedness, and convergence. This group contains 23 Lean files, 29,301 lines, and 1,319 public theorems, of which 522 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{PRE\_TOPC} & Topological Spaces and Continuous Functions \cite{mml_PRE_TOPC}. \newline {\footnotesize Beata Padlewska, Agata Darmochwał, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/pre_topc.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/PRE_TOPC.lean}{Lean} & 904 & 55 & 24 \\[3pt]
\texttt{TOPS\_1} & Subsets of Topological Spaces \cite{mml_TOPS_1}. \newline {\footnotesize Mirosław Wysocki, Agata Darmochwał, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tops_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPS_1.lean}{Lean} & 1,095 & 77 & 25 \\[3pt]
\texttt{CONNSP\_1} & Connected Spaces \cite{mml_CONNSP_1}. \newline {\footnotesize Beata Padlewska, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/connsp_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/CONNSP_1.lean}{Lean} & 1,230 & 51 & 15 \\[3pt]
\texttt{TOPS\_2} & Families of Subsets, Subspaces and Mappings in Topological Spaces \cite{mml_TOPS_2}. \newline {\footnotesize Agata Darmochwał, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tops_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPS_2.lean}{Lean} & 1,196 & 67 & 39 \\[3pt]
\texttt{COMPTS\_1} & Compact Spaces \cite{mml_COMPTS_1}. \newline {\footnotesize Agata Darmochwał, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/compts_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/COMPTS_1.lean}{Lean} & 1,168 & 25 & 5 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Metric spaces and topology of real spaces}
\label{sec:found_MetricAndRealTopology}
Metric spaces, the topology of the real numbers and real spaces, and topological groups. This group contains 15 Lean files, 23,055 lines, and 643 public theorems, of which 232 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{RCOMP\_1} & Topological Properties of Subsets in Real Numbers \cite{mml_RCOMP_1}. \newline {\footnotesize Konrad Raczkowski, Paweł Sadowski, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/rcomp_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RCOMP_1.lean}{Lean} & 1,137 & 32 & 16 \\[3pt]
\texttt{METRIC\_1} & Metric Spaces \cite{mml_METRIC_1}. \newline {\footnotesize Stanisława Kanas, Adam Lecko, Mariusz Startek, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/metric_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/METRIC_1.lean}{Lean} & 999 & 57 & 24 \\[3pt]
\texttt{METRIC\_3} & Metrics in Cartesian Product \cite{mml_METRIC_3}. \newline {\footnotesize Stanisława Kanas, Jan Stankiewicz, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/metric_3.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/METRIC_3.lean}{Lean} & 1,723 & 65 & 25 \\[3pt]
\texttt{TBSP\_1} & Totally Bounded Metric Spaces \cite{mml_TBSP_1}. \newline {\footnotesize Alicia de la Cruz, 1991} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/tbsp_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TBSP_1.lean}{Lean} & 1,356 & 34 & 13 \\[3pt]
\texttt{TOPMETR} & Metric Spaces as Topological Spaces - Fundamental Concepts \cite{mml_TOPMETR}. \newline {\footnotesize Agata Darmochwał, Yatsuka Nakamura, 1991} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/topmetr.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPMETR.lean}{Lean} & 928 & 44 & 19 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Categories, functors, and natural transformations}
\label{sec:found_Categories}
Categories, functors, natural transformations, and opposite categories. This group contains 17 Lean files, 26,245 lines, and 1,265 public theorems, of which 442 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{CAT\_1} & Introduction to Categories and Functors \cite{mml_CAT_1}. \newline {\footnotesize Czesław Byliński, 1989} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/cat_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/CAT_1.lean}{Lean} & 1,507 & 118 & 37 \\[3pt]
\texttt{CAT\_2} & Subcategories and Products of Categories \cite{mml_CAT_2}. \newline {\footnotesize Czesław Byliński, 1990} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/cat_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/CAT_2.lean}{Lean} & 1,601 & 51 & 18 \\[3pt]
\texttt{OPPCAT\_1} & Opposite Categories and Contravariant Functors \cite{mml_OPPCAT_1}. \newline {\footnotesize Czesław Byliński, 1991} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/oppcat_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/OPPCAT_1.lean}{Lean} & 1,124 & 89 & 58 \\[3pt]
\texttt{CAT\_3} & Products and Coproducts in Categories \cite{mml_CAT_3}. \newline {\footnotesize Czesław Byliński, 1992} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/cat_3.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/CAT_3.lean}{Lean} & 1,838 & 104 & 52 \\[3pt]
\texttt{NATTRA\_1} & Natural Transformations. Discrete Categories \cite{mml_NATTRA_1}. \newline {\footnotesize Andrzej Trybulec, 1991} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/nattra_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/NATTRA_1.lean}{Lean} & 1,666 & 76 & 18 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\section{Compendium of Continuous Lattices core}
The core consists of the 36 \texttt{WAYBEL} articles and the 22 \texttt{YELLOW} articles selected as the seeds of the translation. These articles formalize the theory of continuous lattices and its topological and categorical aspects \cite{Gierz1980}. The thematic grouping below is used only to organize this report.

\subsection{Ordered structures and the way-below relation}
\label{sec:ccl_ordered}
Partially ordered and relational structures, directed sets, ideals, filters, bounds, products, and the way-below and auxiliary relations. This group contains 11 Lean files, 15,598 lines, and 863 public theorems, of which 350 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{YELLOW\_0} & Bounds in Posets and Relational Substructures \cite{mml_YELLOW_0}. \newline {\footnotesize Grzegorz Bancerek, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_0.lean}{Lean} & 973 & 86 & 21 \\[3pt]
\texttt{YELLOW\_1} & Boolean Posets, Posets under Inclusion and Products of Relational Structures \cite{mml_YELLOW_1}. \newline {\footnotesize Adam Grabowski, Robert Milewski, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_1.lean}{Lean} & 1,157 & 70 & 29 \\[3pt]
\texttt{WAYBEL\_0} & Directed Sets, Nets, Ideals, Filters, and Maps \cite{mml_WAYBEL_0}. \newline {\footnotesize Grzegorz Bancerek, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_0.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_0.lean}{Lean} & 1,811 & 121 & 41 \\[3pt]
\texttt{YELLOW\_2} & Properties of Relational Structures, Posets, Lattices and Maps \cite{mml_YELLOW_2}. \newline {\footnotesize Mariusz Żynel, Czesław Byliński, 1996} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_2.lean}{Lean} & 1,437 & 65 & 10 \\[3pt]
\texttt{YELLOW\_3} & Cartesian Products of Relations and Relational Structures \cite{mml_YELLOW_3}. \newline {\footnotesize Artur Korniłowicz, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_3.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_3.lean}{Lean} & 1,228 & 74 & 43 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Continuous, algebraic, and meet-continuous lattices}
\label{sec:ccl_lattices}
Continuous, algebraic, arithmetic, distributive, and meet-continuous lattices, including prime elements, closure operators, quotients, and free continuous lattices. This group contains 16 Lean files, 27,916 lines, and 874 public theorems, of which 298 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{WAYBEL\_2} & Meet-continuous Lattices \cite{mml_WAYBEL_2}. \newline {\footnotesize Artur Korniłowicz, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_2.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_2.lean}{Lean} & 2,791 & 88 & 28 \\[3pt]
\texttt{WAYBEL\_5} & The Equational Characterization of Continuous Lattices \cite{mml_WAYBEL_5}. \newline {\footnotesize Mariusz Żynel, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_5.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_5.lean}{Lean} & 2,543 & 80 & 14 \\[3pt]
\texttt{WAYBEL\_6} & Irreducible and Prime Elements \cite{mml_WAYBEL_6}. \newline {\footnotesize Beata Madras, 1996} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_6.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_6.lean}{Lean} & 1,688 & 43 & 12 \\[3pt]
\texttt{WAYBEL\_7} & Prime Ideals and Filters \cite{mml_WAYBEL_7}. \newline {\footnotesize Grzegorz Bancerek, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_7.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_7.lean}{Lean} & 2,401 & 58 & 22 \\[3pt]
\texttt{WAYBEL\_8} & Algebraic Lattices \cite{mml_WAYBEL_8}. \newline {\footnotesize Robert Milewski, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_8.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_8.lean}{Lean} & 1,030 & 40 & 13 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Scott and Lawson topologies}
\label{sec:ccl_topologies}
The Scott and Lawson topologies, convergence, sober and Baire spaces, and topologies consistent with an ordering. This group contains 13 Lean files, 20,420 lines, and 707 public theorems, of which 264 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{YELLOW\_8} & Baire Spaces, Sober Spaces \cite{mml_YELLOW_8}. \newline {\footnotesize Andrzej Trybulec, 1997} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_8.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_8.lean}{Lean} & 898 & 39 & 12 \\[3pt]
\texttt{YELLOW\_6} & Moore-Smith Convergence \cite{mml_YELLOW_6}. \newline {\footnotesize Andrzej Trybulec, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_6.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_6.lean}{Lean} & 1,547 & 76 & 11 \\[3pt]
\texttt{WAYBEL11} & Scott Topology \cite{mml_WAYBEL11}. \newline {\footnotesize Andrzej Trybulec, 1997} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel11.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL11.lean}{Lean} & 1,409 & 52 & 10 \\[3pt]
\texttt{YELLOW\_9} & Bases and Refinements of Topologies \cite{mml_YELLOW_9}. \newline {\footnotesize Grzegorz Bancerek, 1998} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_9.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_9.lean}{Lean} & 1,646 & 63 & 32 \\[3pt]
\texttt{WAYBEL12} & On the Baire Category Theorem \cite{mml_WAYBEL12}. \newline {\footnotesize Artur Korniłowicz, 1997} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel12.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL12.lean}{Lean} & 1,623 & 56 & 20 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Injective spaces and retracts}
\label{sec:ccl_injective}
Injective topological spaces, retracts, and the relationship between continuous lattices and topological spaces. This group contains 4 Lean files, 8,947 lines, and 263 public theorems, of which 71 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{WAYBEL18} & Injective Spaces \cite{mml_WAYBEL18}. \newline {\footnotesize Jarosław Gryko, 1998} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel18.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL18.lean}{Lean} & 2,283 & 52 & 10 \\[3pt]
\texttt{WAYBEL25} & Injective Spaces, Part II \cite{mml_WAYBEL25}. \newline {\footnotesize Artur Korniłowicz, Jarosław Gryko, 1999} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel25.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL25.lean}{Lean} & 2,327 & 70 & 29 \\[3pt]
\texttt{YELLOW16} & Retracts and Inheritance \cite{mml_YELLOW16}. \newline {\footnotesize Grzegorz Bancerek, 1999} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow16.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW16.lean}{Lean} & 2,109 & 71 & 23 \\[3pt]
\texttt{WAYBEL26} & Continuous Lattices between T₀ Spaces \cite{mml_WAYBEL26}. \newline {\footnotesize Grzegorz Bancerek, 1999} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel26.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL26.lean}{Lean} & 2,228 & 70 & 9 \\[3pt]
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Scott-continuous maps and function spaces}
\label{sec:ccl_functions}
Scott-continuous functions and spaces of maps preserving directed suprema. This group contains 3 Lean files, 5,964 lines, and 193 public theorems, of which 62 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{WAYBEL17} & Scott-Continuous Functions \cite{mml_WAYBEL17}. \newline {\footnotesize Adam Grabowski, 1998} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel17.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL17.lean}{Lean} & 1,793 & 67 & 13 \\[3pt]
\texttt{WAYBEL24} & Scott-Continuous Functions, Part II \cite{mml_WAYBEL24}. \newline {\footnotesize Adam Grabowski, 1999} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel24.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL24.lean}{Lean} & 1,654 & 60 & 25 \\[3pt]
\texttt{WAYBEL27} & Function Spaces in the Category of Directed Suprema Preserving Maps \cite{mml_WAYBEL27}. \newline {\footnotesize Grzegorz Bancerek, Adam Naumowicz, 1999} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel27.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL27.lean}{Lean} & 2,517 & 66 & 24 \\[3pt]
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Galois connections, categories, and duality}
\label{sec:ccl_duality}
Galois connections, categorical constructions, duality, and morphisms into chains. This group contains 7 Lean files, 14,412 lines, and 634 public theorems, of which 192 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{WAYBEL\_1} & Galois Connections \cite{mml_WAYBEL_1}. \newline {\footnotesize Czesław Byliński, 1996} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel_1.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL_1.lean}{Lean} & 2,562 & 112 & 13 \\[3pt]
\texttt{YELLOW\_7} & Duality in Relation Structures \cite{mml_YELLOW_7}. \newline {\footnotesize Grzegorz Bancerek, 1996} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow_7.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW_7.lean}{Lean} & 704 & 60 & 16 \\[3pt]
\texttt{YELLOW18} & Concrete Categories \cite{mml_YELLOW18}. \newline {\footnotesize Grzegorz Bancerek, 2001} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow18.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW18.lean}{Lean} & 3,619 & 98 & 21 \\[3pt]
\texttt{YELLOW20} & Miscellaneous Facts about Functors \cite{mml_YELLOW20}. \newline {\footnotesize Grzegorz Bancerek, 2001} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow20.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW20.lean}{Lean} & 2,283 & 68 & 32 \\[3pt]
\texttt{YELLOW21} & Categorial Background for Duality Theory \cite{mml_YELLOW21}. \newline {\footnotesize Grzegorz Bancerek, 2001} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow21.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW21.lean}{Lean} & 1,548 & 66 & 29 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\subsection{Weights and compactness}
\label{sec:ccl_compactness}
Weights of continuous lattices, characterizations of compactness, Tychonoff's theorem, and compactness of the lim-inf topology. This group contains 4 Lean files, 4,099 lines, and 153 public theorems, of which 57 are frontier theorems.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.105\linewidth}>{\raggedright\arraybackslash}p{0.425\linewidth}>{\raggedright\arraybackslash}p{0.125\linewidth}rrr}
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endfirsthead
\toprule
Article & Title and original authors & Sources & Lines & Thms. & Front. \\
\midrule
\endhead
\bottomrule
\endfoot
\texttt{WAYBEL31} & Weights of Continuous Lattices \cite{mml_WAYBEL31}. \newline {\footnotesize Robert Milewski, 2000} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel31.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL31.lean}{Lean} & 1,331 & 40 & 12 \\[3pt]
\texttt{YELLOW17} & The Tichonov Theorem \cite{mml_YELLOW17}. \newline {\footnotesize Bartłomiej Skorulski, 2000} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow17.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW17.lean}{Lean} & 534 & 25 & 4 \\[3pt]
\texttt{YELLOW19} & On the characterizations of compactness \cite{mml_YELLOW19}. \newline {\footnotesize Grzegorz Bancerek, Noboru Endou, Yuji Sakai, 2001} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/yellow19.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/YELLOW19.lean}{Lean} & 1,250 & 48 & 18 \\[3pt]
\texttt{WAYBEL33} & Compactness of Lim-inf Topology \cite{mml_WAYBEL33}. \newline {\footnotesize Grzegorz Bancerek, Noboru Endou, 2001} {\footnotesize Literature: \cite{Gierz1980}} & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/vendor/mml/waybel33.miz}{Mizar} / \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WAYBEL33.lean}{Lean} & 984 & 40 & 23 \\[3pt]
\end{longtable}
\setcounter{table}{\value{savedtable}}}
\section{Theorem dependency graph}
The theorem dependency graph has one node for each of the 27,050 public theorems in the 369 translated files. An edge runs from a theorem to a theorem on which it depends. The direct graph records immediate references between public theorems. The effective graph also follows paths through definitions and private or compiler-generated auxiliary declarations. The analysis closes through 10,262 private or auxiliary theorems; the library additionally contains 12,261 non-theorem constants.

A frontier theorem is one that no other public theorem uses. Collectively, the frontier theorems cover all 27,050 public theorems. Both graphs are acyclic.

\begin{table}[H]
\centering
\small
\begin{tabular}{lrr}
\toprule
Statistic & Effective graph & Direct graph \\
\midrule
Public theorems & 27,050 & 27,050 \\
Dependency edges & 659,130 & 120,058 \\
Mean dependencies per theorem & 24.37 & 4.44 \\
Weakly connected components & 2 & 1,191 \\
Largest weakly connected component & 27,049 & 25,765 \\
Isolated theorems & 1 & 1,136 \\
Frontier theorems & 10,494 & 10,756 \\
Maximum depth (edges) & 127 & 119 \\
\bottomrule
\end{tabular}
\caption{Statistics of the effective and direct theorem dependency graphs.}
\label{tab:graph}
\end{table}

The effective graph is almost entirely connected: one component contains 27,049 theorems, and the only isolated theorem is \texttt{PreSet.equiv\_iff} in \texttt{HIDDEN}. A longest effective chain ends at \texttt{PRE\_FF.th14} and has 127 edges; a longest direct chain ends at \texttt{SERIES\_1.th37} and has 119 edges.

Of the 10,494 effective frontier theorems (38.79\% of all public theorems), 9,197 belong to supporting articles, 3 to \texttt{HIDDEN}, and 1,294 to the Compendium core.

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth,height=0.78\textheight,keepaspectratio]{theorem_depgraph_stats.png}
\caption{Public theorems, Lean lines, and the proportion of frontier theorems in each domain, with foundations and the Compendium core distinguished by color.}
\label{fig:stats}
\end{figure}

\subsection{Composition of the frontier}
\begin{table}[H]
\centering
\small
\begin{tabular}{lr}
\toprule
Kind of frontier theorem & Count \\
\midrule
Numbered Mizar theorems & 7,770 \\
Auxiliary and named theorems & 2,024 \\
Definitional theorems & 362 \\
Registrations and clusters & 236 \\
Mizar lemmas & 98 \\
Schemes & 4 \\
\midrule
Total & 10,494 \\
\bottomrule
\end{tabular}
\caption{Effective frontier theorems classified by their Lean names.}
\end{table}

\subsection{Theorems of highest degree}
Out-degree is the number of theorems on which a theorem depends. In-degree is the number of theorems that depend on it. Table~\ref{tab:degrees} lists the ten highest-degree theorems in each direction for the effective graph, and Table~\ref{tab:directdegrees} gives the corresponding results for the direct graph.

\begin{table}[H]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr@{\hspace{1.2em}}lr}
\toprule
Theorem & Out-degree & Theorem & In-degree \\
\midrule
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SPPOL_2.lean}{\texttt{SPPOL\_2.lm16}} & 157 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HIDDEN.lean}{\texttt{PreSet.equiv\_symm}} & 27,033 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SPPOL_1.lean}{\texttt{SPPOL\_1.th38}} & 146 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HIDDEN.lean}{\texttt{PreSet.equiv\_refl}} & 27,031 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SPPOL_1.lean}{\texttt{SPPOL\_1.th37}} & 145 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HIDDEN.lean}{\texttt{PreSet.equiv\_trans}} & 27,031 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPREAL2.lean}{\texttt{TOPREAL2.th5}} & 138 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HIDDEN.lean}{\texttt{TarskiSet.sound}} & 26,421 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/PRE_POLY.lean}{\texttt{PRE\_POLY.th63}} & 133 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_0.lean}{\texttt{XBOOLE\_0.sch\_separation}} & 25,739 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SPPOL_2.lean}{\texttt{SPPOL\_2.th55}} & 128 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{\texttt{TARSKI.upairPre\_equiv}} & 25,484 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/GOBOARD2.lean}{\texttt{GOBOARD2.th12}} & 126 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{\texttt{TARSKI.singletonPre\_equiv}} & 25,273 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPREAL2.lean}{\texttt{TOPREAL2.th6}} & 126 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{\texttt{TARSKI.unionPre\_equiv}} & 25,210 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/GOBOARD5.lean}{\texttt{GOBOARD5.exists\_special\_circular\_standard}} & 125 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_0.lean}{\texttt{XBOOLE\_0.empty\_exists}} & 24,591 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SPPOL_2.lean}{\texttt{SPPOL\_2.th32}} & 125 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ZFMISC_1.lean}{\texttt{ZFMISC\_1.boolPre\_equiv}} & 22,000 \\
\bottomrule
\end{tabular}
\caption{Highest out-degrees and in-degrees in the effective theorem graph.}
\label{tab:degrees}
\end{table}
\begin{table}[H]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr@{\hspace{1.2em}}lr}
\toprule
Theorem & Out-degree & Theorem & In-degree \\
\midrule
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ZF_REFLE.lean}{\texttt{ZF\_REFLE.th20}} & 74 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FUNCT_1.lean}{\texttt{FUNCT\_1.def3}} & 1,545 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/SPPOL_2.lean}{\texttt{SPPOL\_2.lm16}} & 72 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_0.lean}{\texttt{XBOOLE\_0.def4}} & 1,435 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPMETR2.lean}{\texttt{TOPMETR2.th3}} & 71 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{\texttt{TARSKI.def1}} & 1,289 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/WSIERP_1.lean}{\texttt{WSIERP\_1.th38}} & 70 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/ZFMISC_1.lean}{\texttt{ZFMISC\_1.th87}} & 1,256 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/HEINE.lean}{\texttt{HEINE.th4}} & 66 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_0.lean}{\texttt{XBOOLE\_0.empty\_iff}} & 1,247 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TOPREAL1.lean}{\texttt{TOPREAL1.th9}} & 64 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/TARSKI.lean}{\texttt{TARSKI.extensionality}} & 1,216 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/MSAFREE.lean}{\texttt{MSAFREE.th16}} & 60 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/AXIOMS.lean}{\texttt{AXIOMS.sep\_iff}} & 1,122 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/NUMBERS.lean}{\texttt{NUMBERS.th2}} & 58 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/XBOOLE_0.lean}{\texttt{XBOOLE\_0.def3}} & 1,077 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/BORSUK_2.lean}{\texttt{BORSUK\_2.pathAdd\_isPath}} & 57 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FINSEQ_1.lean}{\texttt{FINSEQ\_1.len\_isNatural}} & 765 \\
\href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/RLVECT_5.lean}{\texttt{RLVECT\_5.th6}} & 57 & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/FUNCT_1.lean}{\texttt{FUNCT\_1.th2}} & 743 \\
\bottomrule
\end{tabular}
\caption{Highest out-degrees and in-degrees in the direct theorem graph.}
\label{tab:directdegrees}
\end{table}
\section{Capstone pyramid}
The capstone pyramid packages the frontier into successively larger conjunctions. At the first level, each of the 368 translated files that has frontier theorems contributes one article capstone, including \texttt{HIDDEN}. \texttt{TOPMETR2} has no frontier theorems of its own, because its public theorems are used by other theorems; its results are therefore covered through those theorems. The second level combines articles into 176 families, and the third combines families into 15 mathematical domains. The 15 domain capstones together cover all 27,050 public theorems.

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth,height=0.65\textheight,keepaspectratio]{capstone_pyramid.png}
\caption{Aggregation of the public theorems into frontier theorems and the three levels of capstone theorems.}
\label{fig:pyramid}
\end{figure}

\begin{table}[H]
\centering
\small
\begin{tabular}{llrr}
\toprule
Mathematical content & Lean file & Level & Lines \\
\midrule
Article capstones, first part & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/Capstone/Articles1.lean}{\texttt{Articles1.lean}} & 1 & 3,737 \\
Article capstones, second part & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/Capstone/Articles2.lean}{\texttt{Articles2.lean}} & 1 & 2,622 \\
Article capstones, third part & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/Capstone/Articles3.lean}{\texttt{Articles3.lean}} & 1 & 2,182 \\
Article capstones, fourth part & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/Capstone/Articles4.lean}{\texttt{Articles4.lean}} & 1 & 2,142 \\
Article-family capstones & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/Capstone/Families.lean}{\texttt{Families.lean}} & 2 & 844 \\
Mathematical-domain capstones & \href{https://github.com/catskillsresearch/MizarCCL/blob/main/MizarCCL/Capstone/Domains.lean}{\texttt{Domains.lean}} & 3 & 201 \\
\midrule
Total & & & 11,728 \\
\bottomrule
\end{tabular}
\caption{Files of the capstone pyramid.}
\end{table}

The capstone domains group related article families and therefore differ slightly from the two-layer classification of this report: the continuous-lattices domain capstone includes the five supporting articles separated out above.

{\small
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.58\linewidth}rr}
\toprule
Domain capstone & Family capstones & Article capstones \\
\midrule
\endfirsthead
\toprule
Domain capstone & Family capstones & Article capstones \\
\midrule
\endhead
\bottomrule
\endfoot
Sets and finite sets & 13 & 14 \\
Relations and functions & 20 & 29 \\
Finite sequences and finite operations & 5 & 12 \\
Ordinals, cardinals, and well-orderings & 5 & 16 \\
Formal logic, set-theoretic models, and discrete structures & 21 & 33 \\
Number systems and arithmetic & 21 & 32 \\
Sequences, real functions, measure, and probability & 13 & 24 \\
Groups, monoids, and universal algebra & 25 & 48 \\
Linear spaces and geometry & 10 & 28 \\
Orders, lattices, and filters & 7 & 15 \\
The way-below relation & 1 & 36 \\
Continuous lattices and domain theory & 3 & 27 \\
General topology & 15 & 23 \\
Metric spaces and topology of real spaces & 9 & 14 \\
Categories, functors, and natural transformations & 8 & 17 \\
\midrule
Total & 176 & 368 \\
\end{longtable}
\setcounter{table}{\value{savedtable}}}

\section{Palomar Challenge}
The Palomar submission presents a curated sample of eight theorems on continuous lattices in \texttt{Challenge.lean}. Palomar requires this file to be standalone, with no imports of project modules, and limits it to fewer than 1,000 lines and fewer than 100 KiB. The full capstone statements and their definitions exceed those limits. The Challenge uses only Lean core and contains 956 lines (56.5 KiB). All of its definitions are concrete, and its statements retain the explicit hypotheses of the library, including Tarski-class hypotheses. Table~\ref{tab:palomar} lists the eight theorems and the number of public theorems reached by each proof.

Four of the eight statements carry a Tarski-class existence hypothesis. The Lawson Hausdorff theorem \texttt{WAYBEL19.Lawson\_isHausdorff}, the theorem \texttt{WAYBEL14.th32} that a continuous complete Scott lattice is compact, locally compact, sober and Baire, and the theorem \texttt{WAYBEL25.th38} that every injective T0 space is compact, locally compact and sober, each assume that some Tarski class contains the transitive closure of the carrier of the structure in question. The function-space theorem \texttt{WAYBEL27.th43} assumes that some Tarski class contains the transitive closure of the source carrier, the carrier of the domain of the maps. The other four theorems, \texttt{WAYBEL29.reg\_Omega\_injective\_Scott}, \texttt{WAYBEL29.reg\_Scott\_injective\_T0}, \texttt{WAYBEL\_4.th52} and \texttt{WAYBEL15.th29}, have no Tarski-class hypothesis. The function-space theorem states that the pointwise-ordered space of directed-suprema-preserving maps between continuous complete lattices is continuous.

{\small
\setcounter{savedtable}{\value{table}}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.335\linewidth}>{\raggedright\arraybackslash}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.27\linewidth}r}
\toprule
Declaration & Mizar source & Compendium & Coverage \\
\midrule
\endhead
\texttt{WAYBEL29.reg\_Omega\_injective\_Scott} & WAYBEL29 and WAYBEL25:37 & Theorem 3.8(ii, part b), p.~124 & 701 \\
\texttt{WAYBEL29.reg\_Scott\_injective\_T0} & WAYBEL29 and WAYBEL25:12 & Theorem 3.8(i, part a), p.~124 & 217 \\
\texttt{WAYBEL25.th38} & WAYBEL25:38 & -- & 1,083 \\
\texttt{WAYBEL14.th32} & WAYBEL14:32 & Corollary II-1.13, p.~106 & 746 \\
\texttt{WAYBEL19.Lawson\_isHausdorff} & WAYBEL19 reg. & Theorem 1.10, p.~146 & 592 \\
\texttt{WAYBEL27.th43} & WAYBEL27:43 & Theorem 2.8, p.~116 & 1,155 \\
\texttt{WAYBEL\_4.th52} & WAYBEL\_4:52 & -- & 160 \\
\texttt{WAYBEL15.th29} & WAYBEL15:29 & Theorem 4.18 (2) and (4) & 812 \\
\bottomrule
\caption{Curated theorems in the Palomar Challenge.}
\label{tab:palomar}
\end{longtable}
\setcounter{table}{\value{savedtable}}}

Together, the eight theorems reach 1,547 of 27,050 user-declared public theorems (5.72\%) in the theorem-level proof dependency graph. The 15 domain capstones cover all 27,050 theorems in the library build; continuous integration builds these capstones and checks that they use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The Comparator configuration also lists 20 supporting theorems used by the inlined definitions. Comparator ignores proof bodies only for theorems listed in \texttt{theorem\_names}; listing these supporting theorems therefore allows the Challenge to omit their proofs, while Comparator still checks that \texttt{Solution.lean} proves the same statements.

\begin{sloppypar}
These 20 supporting theorems are the foundational declarations checked by this configuration: \texttt{PreSet.equiv\_refl}, \texttt{PreSet.equiv\_symm}, \texttt{PreSet.equiv\_trans}, \texttt{TarskiSet.sound}, \texttt{TARSKI.singletonPre\_equiv}, \texttt{TARSKI.upairPre\_equiv}, \texttt{TARSKI.unionPre\_equiv}, \texttt{XBOOLE\_0.sch\_separation}, \texttt{XBOOLE\_0.empty\_exists}, \texttt{XBOOLE\_0.def4}, \texttt{ZFMISC\_1.boolPre\_equiv}, \texttt{RELAT\_1.sch\_RelExistence}, \texttt{RELAT\_1.dom\_iff}, \texttt{FUNCT\_1.sch\_Lambda}, \texttt{ORDINAL1.sch\_OrdinalMin}, \texttt{ORDINAL1.omega\_hex}, \texttt{CARD\_1.card\_exists}, \texttt{AXIOMS.sep\_iff}, \texttt{CLASSES1.sep\_exists}, \texttt{CLASSES1.tcSeq\_exists}.
\end{sloppypar}

\section{Conclusion}
The MizarCCL library provides a Lean~4 translation of the 368 Mizar articles in the dependency closure of the Compendium of Continuous Lattices, together with \texttt{HIDDEN}. Its foundations and support layer and its Compendium core are linked article by article to the original Mizar sources, and its capstone pyramid collects the translated results into 15 domain theorems. The mathematical results are those of the original Mizar articles and the Compendium; this work is a formalization of that existing body of mathematics.

\clearpage
\section{References}
{\footnotesize
\bibliographystyle{plainnat}
\bibliography{references}
}
\end{document}